\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\hypersetup{pdftitle={Eight Infinite Families of Strongly Pseudoperfect Numbers That Are Not Extremely Strongly Pseudoperfect},pdfauthor={Angelo Mellino}}
\title{Eight Infinite Families of Strongly Pseudoperfect Numbers That Are Not Extremely Strongly Pseudoperfect}
\author{Angelo Mellino\\\small Belgium\quad ORCID: \href{https://orcid.org/0009-0009-3974-8626}{0009-0009-3974-8626}}
\date{2 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We establish eight infinite families of strongly pseudoperfect integers that are not extremely strongly pseudoperfect, of the form $mp^k$ for fixed pairs $(m,p)$ and every positive integer $k$. A carry argument reduces the divisor-sum conditions for arbitrary exponents to finite subset-sum conditions on the divisors of $m$. Explicit certificates and exhaustive integer computations establish the eight families. These integers give infinitely many counterexamples to the implication in Question 39 of McCormack and Zelinsky (arXiv:2312.11661v4). We claim no priority for the negative answer.
\end{abstract}
\noindent\textbf{Keywords:} strongly pseudoperfect numbers; divisor sums; prime powers; subset sums.\\
\textbf{MSC 2020:} 11A25 (primary), 11Y55 (secondary).
\section{Definitions and result}
Let $n$ be a positive integer. Let $D(n)$ be the set of positive divisors of $n$ and $\sigma(n)=\sum_{d\mid n}d$. Following Wang and Zelinsky \cite{WZ}, we call $n$ strongly pseudoperfect (SP) if there is a subset $S\subseteq D(n)$ closed under $d\mapsto n/d$ with $\sum_{d\in S}d=2n$. Such an $S$ is an SP representation. We call $n$ extremely strongly pseudoperfect (ESP) if some SP representation contains $n$, or equivalently $1$. McCormack and Zelinsky \cite[Section 4]{MZ} additionally require an SP integer to be pseudoperfect, meaning that it is a sum of distinct proper divisors (see also \cite{OEIS}). For the integers studied in Theorem~\ref{main}, the definitions agree (Remark~\ref{pseudo}). Question 39 of \cite{MZ} (v4) asks whether every SP integer is ESP. The scope of this note is a reduction valid for every exponent and eight explicit infinite families; no claim is made about the first counterexamples. Other infinite constructions of SP numbers appear in \cite{WZ}.
\begin{theorem}\label{main}
For every integer $k\geq1$ and each of the following eight pairs $(m,p)$, the integer $mp^k$ is SP but not ESP:
\[
\begin{array}{rrrr}
(360,1087)&(420,1231)&(960,2851)&(1200,3691)\\
(4860,14557)&(7080,20389)&(7740,23017)&(14940,43189).
\end{array}
\]
\end{theorem}
The proof is computer-assisted: it combines a general reduction valid for every exponent (Theorem~\ref{transfer}) with exhaustive finite computation (Section~\ref{certsection}). No bound on the exponent is required.
\section{Reduction to finite divisor subsets}
Fix a positive integer $m$ and a prime $p\nmid m$ such that $\sigma(m)\leq 2p-2$. Write $D=D(m)$, $C(T)=\{m/d:d\in T\}$ and $s(T)=\sum_{d\in T}d$ for $T\subseteq D$.
The hypothesis is equivalent to $p\geq\sigma(m)/2+1$. McCormack and Zelinsky \cite[Proposition 37]{MZ} already exclude $mp$ when $p>\sigma(m)$ by separating divisors according to divisibility by $p$. Wang and Zelinsky \cite[Theorem 5]{WZ} also use divisor layers in their study of powers. Ma and Zhang \cite[Theorem 2]{MaZhang} use a finite carry graph to characterize admissible exponents for a fixed positive odd part in base two. Here the bound on $\sigma(m)$ forces the carries in the lower layers to lie in $\{0,1\}$ and yields the explicit criterion below. The criterion below concerns the stated regime; when $p>\sigma(m)$ its outer condition has no solution.
\begin{theorem}\label{transfer}
Let $m$ be a positive integer and $p$ a prime not dividing $m$ such that $\sigma(m)\leq2p-2$. Put $D=D(m)$ and, for $T\subseteq D$, let $C(T)=\{m/d:d\in T\}$ and $s(T)=\sum_{d\in T}d$. For every integer $k\geq1$, the integer $mp^k$ is SP if and only if there is a subset $A\subseteq D$ satisfying
\begin{equation}\label{outer}
 s(A)=p,\qquad s(C(A))=2m-1,
\end{equation}
and the following additional condition, when applicable:
\begin{itemize}
\item $k=1$: no further condition;
\item $k$ even: there is $B\subseteq D$ with $C(B)=B$ and $s(B)=p-1$;
\item $k\geq3$ odd: there is $B\subseteq D$ with $s(B)=s(C(B))=p-1$.
\end{itemize}
The same characterization holds for ESP with the additional requirement $1\in A$.
\end{theorem}
\begin{proof}
Every divisor of $mp^k$ has a unique form $dp^j$, $d\in D$, $0\leq j\leq k$. For any candidate representation, let $A_j$ be the selected subset in layer $j$ and set $u_j=s(A_j)$. Closure under complementary divisors is equivalent to $A_{k-j}=C(A_j)$. The total sum condition is
\[
\sum_{j=0}^k u_jp^j=2mp^k.
\]
For $0\leq j\leq k$, put $c_j=p^{-j}\sum_{i<j}u_i p^i$. Since $\sum_{i<j}u_i p^i=2mp^k-\sum_{i\geq j}u_i p^i$ is divisible by $p^j$, each $c_j$ is a nonnegative integer, and
\[
c_0=0,\qquad u_j+c_j=pc_{j+1}\ (0\leq j<k),\qquad u_k+c_k=2m.
\]
Since $0\leq u_j\leq\sigma(m)\leq2p-2$, induction gives $0\leq c_j\leq1$: if $c_j\leq1$, then $u_j+c_j\leq2p-1$. If $c_1=0$, then $A_0=\varnothing$, so $A_k=\varnothing$ and $2m=c_k\leq1$, a contradiction. Thus $c_1=1$. Whenever $c_j=1$ for $1\leq j<k$, the positive multiple $u_j+1$ of $p$ forces $c_{j+1}=1$. Therefore
\begin{equation}\label{sums}
u_0=p,\qquad u_k=2m-1,\qquad u_j=p-1\quad(0<j<k).
\end{equation}
Together with closure this proves necessity, including the middle-layer condition for even $k$ and paired-layer condition for odd $k\geq3$. For even $k\geq4$, each pair of distinct interior layers also requires a set $B'$ with $s(B')=s(C(B'))=p-1$. This condition follows from the existence of a symmetric $B$ by taking $B'=B$.

Conversely, choose $A_0=A$, $A_k=C(A)$. For even $k$, use the symmetric set $B$ in every interior layer. For odd $k\geq3$, choose $B$ in the lower interior half and $C(B)$ in the corresponding upper layers. For $k=1$ there are no interior layers. The resulting set is closed and its sum is
\[
p+(p-1)\sum_{j=1}^{k-1}p^j+(2m-1)p^k=2mp^k.
\]
Finally, the divisor $1$ belongs to the representation precisely when $1\in A_0$. This gives the ESP criterion.
\end{proof}
\begin{corollary}\label{cor}
Let $m$ and $p$ satisfy the hypotheses of Theorem~\ref{transfer}. If $mp$ is SP but not ESP and some $B\subseteq D$ satisfies $C(B)=B$, $s(B)=p-1$, then $mp^k$ is SP but not ESP for every $k\geq1$.
\end{corollary}
\begin{proof}
The same outer pair and symmetric interior set give SP for every exponent. Any ESP representation would provide an outer solution containing $1$, which by the case $k=1$ would make $mp$ ESP.
\end{proof}
\begin{remark}\label{pseudo}
In every row of Theorem~\ref{main}, $6\mid m$. For any positive multiple $n$ of $6$, the identity $n/2+n/3+n/6=n$ expresses $n$ as a sum of three distinct proper divisors. Thus every integer in Theorem~\ref{main} is pseudoperfect, and the eight families are counterexamples also under the definition in \cite{MZ} (v4, Question 39).
\end{remark}
\section{Eight finite certificates}\label{certsection}
For an outer set $A$, write $F=D\setminus A$ and put $t=\sigma(m)$. For a symmetric middle set $B$, write $G=D\setminus B$. The conditions become
\begin{equation}
\begin{aligned}
s(F)&=t-p, & s(C(F))&=t-2m+1,\\
C(G)&=G, & s(G)&=t-p+1.
\end{aligned}
\end{equation}
For each row of Table~\ref{tab:counts}, exhaustive enumeration finds exactly one $F$ with the two required sums. The unique set contains $1$ (Table~\ref{tab:sets}), so no outer solution $A$ can contain $1$. A symmetric $G$ also exists in every row. Each $p$ is prime by trial division through $\lfloor\sqrt p\rfloor$, $p\nmid m$, and $t\leq2p-2$. Corollary~\ref{cor} proves Theorem~\ref{main}.
\begin{table}[h!]
\centering\small
\begin{tabular}{rrrrrrrrr}
\toprule
$m$&$p$&$t$&$|D|$&$s(F)$&$s(C(F))$&\# $F$&\# $F\not\ni1$&\# $G$\\\midrule
360&1087&1170&24&83&451&1&0&1\\
420&1231&1344&24&113&505&1&0&1\\
960&2851&3048&28&197&1129&1&0&1\\
1200&3691&3844&30&153&1445&1&0&1\\
4860&14557&15288&36&731&5569&1&0&1\\
7080&20389&21600&32&1211&7441&1&0&1\\
7740&23017&24024&36&1007&8545&1&0&1\\
14940&43189&45864&36&2675&15985&1&0&1\\
\bottomrule
\end{tabular}
\caption{Exact finite enumeration counts for the stated constraints on $F$ and $G$. The count of $F$ not containing $1$ is zero in every row.}\label{tab:counts}
\end{table}
\begin{table}[h!]
\centering\small
\begin{tabular}{rll}
\toprule
$m$&$F$&$G$\\\midrule
360&$1,10,12,24,36$&$10,18,20,36$\\
420&$1,7,21,84$&$7,12,35,60$\\
960&$1,12,32,40,48,64$&$10,12,80,96$\\
1200&$1,8,24,40,80$&$20,24,50,60$\\
4860&$1,10,45,81,108,486$&$12,36,54,90,135,405$\\
7080&$1,30,118,236,354,472$&$8,24,295,885$\\
7740&$1,15,45,129,172,645$&$15,30,60,129,258,516$\\
14940&$1,18,166,249,498,747,996$&$15,30,36,45,60,249,332,415,498,996$\\
\bottomrule
\end{tabular}
\caption{Explicit omitted divisor sets (braces suppressed).}\label{tab:sets}
\end{table}
\paragraph{Example.} For $m=360$ and $p=1087$, the set $F=\{1,10,12,24,36\}$ has sum $83$, and $C(F)=\{360,36,30,15,10\}$ has sum $451$. With $t=1170$, the outer set $A=D\setminus F$ satisfies $s(A)=1087=p$ and $s(C(A))=719=2m-1$. The symmetric set $G=\{10,18,20,36\}$ has sum $84$, so $B=D\setminus G$ has sum $1086=p-1$. The resulting representation of $360\cdot1087^k$ is valid for every positive exponent, and the absence of an outer set containing $1$ follows from the enumeration.
\section{Reproducibility and scope}
The finite computation uses only integers. For clarity, the following recurrence also specifies a stand-alone method to reproduce the outer counts without relying on any particular implementation. Given the divisors $d_1,\ldots,d_r$ of $m$, let $H_i(x,y)$ count subsets of the first $i$ divisors having sum $x$ and complementary sum $y$. Set $H_0(0,0)=1$ and $H_0(x,y)=0$ otherwise, with negative arguments always zero. Then
\[
H_i(x,y)=H_{i-1}(x,y)+H_{i-1}(x-d_i,y-m/d_i).
\]
The recurrence partitions the subsets according to whether they contain $d_i$; it is exhaustive and has no duplicates. Evaluate $H_r(t-p,t-2m+1)$, and repeat with the divisor $1$ excluded from the input list. These evaluations respectively give the total outer count and the ESP outer count. The latter must vanish. For $G$, partition $D$ into the disjoint orbits of $C$, including a singleton when $m$ is a square. Apply ordinary subset-sum counting to the orbit weights and target $t-p+1$. Every symmetric $G$ is uniquely a union of these orbits.

Two implementations were run: a meet-in-the-middle enumeration of the two-coordinate sums and a bitset dynamic program that distinguishes zero, one, and at least two solutions, with a separate orbit-counting dynamic program. Both reproduced the counts in Table~\ref{tab:counts}. Direct explicit constructions were additionally checked at $k=1,2,3,4,8,16,32$ for every family. Both implementations were developed with ChatGPT assistance in Python. A separate Python reimplementation with Claude assistance, prepared without access to the original code, reproduced the finite certificates, checked 344 explicit constructions (including the original 56), and compared predicted and direct representation counts. The supplementary enumeration covered positive integers $m\leq200$, primes $p\leq\sigma(m)$ not dividing $m$, and positive integers $k$ with $mp^k\leq400{,}000$. The predicted and direct counts agreed in all 3,600 instances satisfying $\sigma(m)\leq2p-2$. Tests outside this bound were diagnostic only. These numerical tests are supplementary; the all-exponent conclusion follows from Theorem~\ref{transfer} and the finite counts, not from extrapolation.

The eight families are pairwise disjoint: the primes are distinct, and for any two distinct rows $i,j$, neither $p_i$ divides $m_j$ nor $p_j$ divides $m_i$, as is verified by direct divisibility. Consequently $p_i$ divides the integers in its own family but not those in another family.

We do not claim a classification of SP integers that are not ESP, priority for the first counterexamples, or an answer to Question 21 of \cite{WZ}, concerning powers of arbitrary SP integers. Theorem 5 of \cite{WZ} does not apply to the integers $mp$ in Theorem~\ref{main}, since they are not ESP. No occurrence of these particular families or of Theorem~\ref{transfer} was identified in the literature consulted; this does not establish priority.
\paragraph{Data and code availability.} The accompanying verification programs, certificate files, execution records, and reproducibility instructions are packaged for \href{https://github.com/Tako-Oyabun/pseudoperfect-infinite-families/releases/tag/v1.0.0}{GitHub release v1.0.0} of the repository \texttt{Tako-Oyabun/pseudoperfect-infinite-families}. The software is distributed under the \href{https://opensource.org/license/mit}{MIT license}, and the documentation and data under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The programs use exact integer arithmetic; the supplementary reimplementation also uses NumPy for bounded integer calculations. The manuscript is licensed under CC BY 4.0.
\paragraph{AI assistance and contributions.} The author directed the research, selected the question and coordinated the preparation. OpenAI ChatGPT was used extensively to develop mathematical arguments, generate and execute verification code, check the results, and draft the manuscript. Anthropic Claude was used for earlier review and a separate AI-assisted review of the 2 December 2026 manuscript, including reimplementation of the verification computations. ChatGPT also assisted with the editorial consolidation and a subsequent computational cross-check. The arguments and computations have been checked with AI assistance; independent human mathematical review has not been established. No AI system is listed as an author.


\begin{thebibliography}{9}
\bibitem{MZ} T. McCormack and J. Zelinsky, \emph{Weighted Versions of the Arithmetic-Mean-Geometric Mean Inequality and Zaremba's Function}, arXiv:2312.11661v4, 14 September 2026. \url{https://arxiv.org/abs/2312.11661v4}. Question and proposition numbers refer to v4.
\bibitem{WZ} A. Wang and J. Zelinsky, \emph{Strongly Pseudoperfect Numbers}, arXiv:2609.36068v3, 21 October 2026. \url{https://arxiv.org/abs/2609.36068v3}.
\bibitem{OEIS} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, sequence A334405. \url{https://oeis.org/A334405}.
\bibitem{MaZhang} H. Ma and W. Zhang, \emph{McCormack and Zelinsky's Question 38 and a carry graph for strongly pseudoperfect families}, Mathesis, version 2, 27 November 2026. DOI (as recorded by the authors): \href{https://doi.org/10.5281/zenodo.24579322}{10.5281/zenodo.24579322}. \href{https://github.com/mathesis-papers/mccormack-zelinsky-2023-question-38}{Public author repository and manuscript}.
\end{thebibliography}
\end{document}